\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=158mm,textheight=239mm,centering,headsep=14pt]{geometry}
\usepackage{amsmath,amssymb,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdfauthor={Yuanyang Hu},pdftitle={The Bourgain--Spencer expansion in Gaussian media with algebraically decaying correlations}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\rd}{\mathbb R^d}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\epsilon}
\newcommand{\grad}{\nabla}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\mathbox}[1]{\mathinner{\displaystyle #1}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cA}{\mathcal A}
\newcommand{\cF}{\mathcal F}
\title[Algebraic correlations and the mean gradient]{The Bourgain-Spencer expansion in Gaussian media\\ with algebraically decaying correlations}
\author{Yuanyang Hu}
\makeatletter
\renewcommand{\@setauthors}{\begingroup\centering\normalfont
\vskip 11pt\normalsize\authors\par\vskip 3pt
\small School of Mathematics and Statistics, Henan University\par
Kaifeng 475004, China\par\endgroup}
\makeatother
\date{December 20, 2026}
\begin{document}
\begin{abstract}
For each $d\ge2$ and $d<\gamma<2d$, we construct a family of smooth stationary isotropic conductivities whose covariance is asymptotic to a positive multiple of $|x|^{-\gamma}$. A single smooth compactly supported forcing works for the whole family. For each $s>\gamma$, the ratio of the $L^2$ error in the Bourgain-Spencer expansion to $\eps^s$ is unbounded as $\eps\downarrow0$ for every choice of constant tensors and for a set of amplitudes of right density one at zero. The proof uses two radial test functions with disjoint supports.
\end{abstract}
\maketitle
\section{The approximation of the mean gradient}

Does integrability of the covariance of a stationary, uniformly elliptic conductivity suffice for a constant-coefficient expansion of the mean gradient with error $O(\eps^{2d-\eta})$ for every $0<\eta<1$? For each exponent $\gamma$ strictly between $d$ and $2d$, we give a counterexample with covariance of order $|x|^{-\gamma}$. Both the covariance of the underlying Gaussian field and its convolution square root are integrable. The examples can be chosen arbitrarily close to the identity matrix.

Fix $d\ge2$. Write $\cH=L^2(\rd;\R^d)$, with inner product $\ip{\cdot}{\cdot}$ and norm $\norm{\cdot}_2$, and let $\dot H^1(\rd)$ be the completion of $C_c^\infty(\rd)$ in the gradient norm. We identify potentials up to constants and write $\norm{\cdot}_p$ for the spatial $L^p$ norm. Let $a$ be a stationary real symmetric matrix field on a probability space $(\Omega,\cF,\Prob)$, with $\lambda I\le a\le I$ for some $\lambda>0$. Here $I$ is the identity matrix. For $f\in C_c^\infty(\rd;\R^d)$ let $u_\eps\in\dot H^1(\rd)$ solve
\begin{equation}\label{eq:pde}
 -\Div(a(\cdot/\eps)\grad u_\eps)=\Div f
 \quad\text{in }\rd\text{ for }0<\eps\le1.
\end{equation}
Thus $\ip{\grad w}{a(\cdot/\eps)\grad u_\eps+f}=0$ for all $w\in\dot H^1$. By coercivity and the Lax--Milgram theorem, the gradient is unique and $\norm{\grad u_\eps}_2\le\lambda^{-1}\norm f_2$. For jointly measurable $a$, Galerkin approximation on increasing finite-dimensional subspaces with dense union in $\dot H^1$ gives a measurable gradient. Indeed, each finite system has measurable entries and a positive definite matrix. Coercivity gives convergence in the gradient norm for almost every realization. The energy bound thus permits the expectation $\E\grad u_\eps$ in $\cH$.

Let $A_1$ be a positive definite symmetric matrix. For $2\le k\le 2d$ let $A_k$ be a real $(k-1)$-linear map from $(\rd)^{k-1}$ to $\R^{d\times d}$. For a vector field $w$ we write
\[
 A_k\grad^{k-1}w=\sum_{i_1,\ldots,i_{k-1}=1}^d
 A_k[e_{i_1},\ldots,e_{i_{k-1}}]\partial_{i_1}\cdots\partial_{i_{k-1}}w,
\]
where $e_i$ are the coordinate vectors and derivatives are distributional. Put $\cA=(A_1,\ldots,A_{2d})$ and $\mathcal L=-\Div A_1\grad$. Define $v_n\in\dot H^1(\rd)$ by
\begin{equation}\label{eq:rec}
 \begin{aligned}
 \mathcal L v_1&=\Div f &&\text{in }\rd,\\
 \mathcal L v_n&=\Div\sum_{k=2}^n A_k\grad^{k-1}\grad v_{n+1-k}
 &&\text{in }\rd\text{ for }2\le n\le2d .
 \end{aligned}
\end{equation}
The symbol of $\grad\mathcal L^{-1}\Div$ is $-p\otimes p/(p^\top A_1 p)$ for $p\ne0$. By Plancherel's theorem this bounded multiplier preserves every Sobolev space $H^m$, $m\ge0$. Hence $\grad v_1$ has derivatives of all orders in $\cH$. If this holds for $\grad v_1,\ldots,\grad v_{n-1}$, it holds for the sum inside the divergence in \eqref{eq:rec} and therefore for $\grad v_n$. Coercivity gives uniqueness at each step. We set
\begin{equation}\label{eq:proxy}
 U_{\eps,\cA}=\sum_{n=1}^{2d}\eps^{n-1}v_n
 \quad\text{for }0<\eps\le1 .
\end{equation}

Bourgain~\cite{B} and Kim and Lemm~\cite{KL} studied the averaged Green function for small perturbations on the lattice. Duerinckx, Gloria and Lemm~\cite[Conjecture~1.3 and Proposition~2.1]{DGL} related the regularity of the averaged symbol at the origin to higher-order homogenization under suitable mixing assumptions. In the formulation of Duerinckx~\cite[Conjecture~1 and Definition~3.3]{D}, one seeks a single tuple $\cA$ depending only on the law of $a$ such that, for every $f\in C_c^\infty(\rd;\R^d)$,
\begin{equation}\label{eq:target}
 \norm{\E\grad u_\eps-\grad U_{\eps,\cA}}_2\le C_{f,\eta}\eps^{2d-\eta}
 \quad\text{for }0<\eps\le1,\quad 0<\eta<1 .
\end{equation}
Here $C_{f,\eta}$ may depend on the law of $a$ and on $\lambda$. We ask whether the Gaussian assumptions of \cite[Section~2.1, (2.1)--(2.3)]{D} suffice for \eqref{eq:target}.\footnote{Numbered references to results and formulas follow the arXiv versions listed in the bibliography.}

Let $d<\gamma<2d$. Write $B_r=\{x\in\rd:|x|<r\}$ for $r>0$. Fix a radial $\rho\in C_c^\infty(B_1)$ with $\rho\ge0$ and $\int_{\rd}\rho=1$. Choose $c>0$ so that $h(x)=c(1+|x|^2)^{-\gamma/2}$ has integral $1/2$ on $\rd$. Let $\xi$ be real Gaussian white noise, so $\xi$ is a centered Gaussian linear process on $L^2(\rd)$ with covariance given by the $L^2$ inner product. With $*$ denoting convolution, set
\begin{equation}\label{eq:medium}
 \begin{aligned}
 C_0&=\rho+\rho*h,\qquad G(x)=\xi(C_0(x-\cdot)),\qquad b(x)=\sin G(x),\\
 a_t(x)&=\frac{1+t b(x)}{1+t}\, I
 \quad\text{for }x\in\rd,\quad 0<t<1/2 .
 \end{aligned}
\end{equation}
With the Euclidean operator norm on matrices, we have $(1-t)I/(1+t)\le a_t\le I$ and $\norm{a_t-I}_\infty\le2t/(1+t)$. For $0<t<1/2$ let $u_{\eps,t}\in\dot H^1(\rd)$ solve \eqref{eq:pde} with $a=a_t$.
Fix nonnegative radial functions $\phi\in C_c^\infty(B_1)$ and $\psi\in C_c^\infty(B_3\setminus\overline B_2)$, each of integral one. In the theorem and its proof we take $f=\grad\phi$ and $g=\grad\psi$.

We write $|E|$ for Lebesgue measure.

\begin{theorem}\label{th:main}
Consider the family $(a_t)_{0<t<1/2}$ in \eqref{eq:medium} with the fixed forcing $f=\grad\phi$. Let $u_{\eps,t}$ solve \eqref{eq:pde} with coefficient $a_t$ and let $U_{\eps,\cA}$ be given by \eqref{eq:rec}--\eqref{eq:proxy}. For each $s>\gamma$ there is a Borel set $E_s\subset(0,1/2)$ with $|E_s\cap(0,r)|=o(r^m)$ as $r\downarrow0$ for every $m>0$. For every $t\in(0,1/2)\setminus E_s$ and every tuple $\cA$ in \eqref{eq:rec},
\begin{equation}\label{eq:lim}
 \mathbox{\limsup_{\eps\downarrow0}\eps^{-s}
 \norm{\E\grad u_{\eps,t}-\grad U_{\eps,\cA}}_2=+\infty .}
\end{equation}
\end{theorem}

For each fixed $0<\eta<\min\{1,2d-\gamma\}$, Theorem~\ref{th:main} rules out \eqref{eq:target} for every $t\in(0,1/2)\setminus E_{2d-\eta}$. In particular, take $\gamma=d+1/2$ and $s=d+3/4$. For each $t\in(0,1/2)\setminus E_s$, \eqref{eq:lim} excludes \eqref{eq:target} simultaneously for all $0<\eta<1$, since $s<2d-1<2d-\eta$ and $\eps^{2d-\eta}\le\eps^s$ for $0<\eps\le1$.

In the correlated Gaussian setting, Duerinckx, Lemm and Pagano~\cite[Theorem~3.2, Remark~3.3 and Corollary~3.6(ii)]{DLP} obtain orders below $\min\{2d,\gamma\}-K_*\delta$ when the $L^\infty$ distance $\delta$ of the coefficient field from a fixed constant matrix is sufficiently small. The constant $K_*$ depends on the ensemble parameters. Their analysis identifies a change in the leading contributions at $\gamma=2d$. For any fixed $s>\gamma$, Theorem~\ref{th:main} gives examples with arbitrarily small $t$ for which the error exceeds every constant multiple of $\eps^s$ along a sequence $\eps\downarrow0$. For the lattice problem with independent coefficients, Bhagwati and Lemm~\cite{BL} establish sharp decay of the effective kernel at small contrast.

The proof tests the mean gradient against $g=\grad\psi$. For even $n$, the spherical average of the multiplier in $\ip{g}{\grad v_n}$ vanishes by parity. For odd $n$, the pairing is a multiple of $\int_{\rd}\psi(-\Delta)^{(n+1)/2}\phi$, which vanishes by separation of the supports. The quadratic Taylor coefficient of $-\ip{g}{\E\grad u_{\eps,t}}/(1+t)$ at $t=0$ detects the covariance between the two supports. Interpolation in $t$ then gives \eqref{eq:lim} at fixed amplitude.

\section{The covariance and the response to radial data}

For a field $Y$ and a Borel set $D\subset\rd$ put $\cF_Y(D)=\sigma(Y(x):x\in D)$. For $r>0$ define $\alpha_Y(r)$ as the supremum of $|\Prob(U\cap W)-\Prob(U)\Prob(W)|$ over $U\in\cF_Y(D)$ and $W\in\cF_Y(F)$, where $D,F$ range over Borel sets with $\dist(D,F)\ge r$. Write $R_G(x)=\E[G(x)G(0)]$, $V=R_G(0)$ and $B(x)=\E[b(x)b(0)]$. Since $G(x)$ is centered Gaussian, $\E b(x)=0$.

\begin{lemma}\label{lem:cov}
The field $G$ in \eqref{eq:medium} has a smooth stationary isotropic version, and
\begin{equation}\label{eq:decay}
 \int_{\rd}\sup_{|y-x|\le1}|C_0(y)|\dd x<\infty,\qquad
 \lim_{|x|\to\infty}|x|^\gamma R_G(x)=3c,\qquad
 \lim_{|x|\to\infty}|x|^\gamma B(x)=3ce^{-V}.
\end{equation}
For some $C_1$ depending only on $d,\gamma,\rho$,
\begin{equation}\label{eq:mix}
 \alpha_{a_t}(r)\le\alpha_G(r)\le C_1(1+r)^{d-\gamma}
 \quad\text{for }r>0,\quad 0<t<1/2 .
\end{equation}
\end{lemma}
\begin{proof}
Since $\rho$ has integral one and support in $B_1$, $|x|^\gamma h(x-y)\to c$ uniformly for $|y|\le1$ as $|x|\to\infty$. Hence $|x|^\gamma C_0(x)\to c$, which proves the integrability in \eqref{eq:decay}. All derivatives of $C_0$ belong to $L^2$, by Young's inequality applied to the derivatives of $\rho$. For each multi-index $\nu$, the field $\xi(\partial^\nu C_0(x-\cdot))$ has expected squared $L^2$ norm $|B_j|\norm{\partial^\nu C_0}_2^2$ on $B_j$ for each integer $j\ge1$. By the white noise isometry, integration against a smooth test function commutes with $\xi$ by approximation with simple functions. For $\varphi\in C_c^\infty(B_j)$, integration by parts gives $\int_{B_j}\xi(\partial^\nu C_0(x-\cdot))\varphi(x)\dd x=(-1)^{|\nu|}\int_{B_j}G(x)\partial^\nu\varphi(x)\dd x$ in $L^2(\Omega)$. A countable dense set of tests for each $j,\nu$ gives all these weak derivative identities on one event of probability one. Sobolev embedding on the balls gives a smooth representative almost surely. Its local averages converge to $G(x)$ in mean square at each fixed $x$ by continuity of translations of $C_0$ in $L^2$, so it is a version of $G$.

By the isometry and evenness of $C_0$, the covariance at $x,y$ is $R_G(x-y)$ with $R_G=C_0*C_0$. Radiality gives isotropy, and translation invariance of the covariance gives stationarity. Splitting the convolution into two equal integrals yields
\[
 |x|^\gamma R_G(x)=2\int_{|y|\le|x-y|} C_0(y)|x|^\gamma C_0(x-y)\dd y
 \quad\text{for }x\ne0.
\]
On this region $|x-y|\ge|x|/2$, so the integrand is bounded by $C_2 C_0(y)$ with $C_2$ independent of $x$. For fixed $y$ the indicator of $|y|\le|x-y|$ tends to one and $|x|^\gamma C_0(x-y)\to c$. Dominated convergence gives $|x|^\gamma R_G(x)\to2c\int_{\rd} C_0=3c$. The Gaussian characteristic function applied to $G(x)\pm G(0)$ gives $B(x)=e^{-V}\sinh R_G(x)$, proving the second limit.

To prove \eqref{eq:mix}, fix $r>4$ and $\dist(D,F)\ge r$. Let $u,v$ be finite real linear combinations of $\rho(x-\cdot)$ for $x$ in $D,F$, respectively. The corresponding linear combinations of $G$ are $\xi(Tu),\xi(Tv)$, where $Tw=w+h*w$. By $\norm h_1=1/2$, $\norm{Tw}_2\ge\norm w_2/2$. The supports of $u,v$ are separated by at least $r-2$. Expanding the scalar product and using evenness of $h$, we obtain, with $k=2h+h*h$,
\[
 |\E[\xi(Tu)\xi(Tv)]|
 =\left|\int_{\rd}u(k*v)\right|
 \le \norm{u}_2\norm{v}_2\int_{|z|\ge r-2}k(z)\dd z .
\]
Indeed only the indicated part of $k$ contributes, so Young's inequality applies. If $|y+z|\ge r-2$, then at least one of $|y|,|z|$ is at least $(r-2)/2$. Thus the integral of $h*h$ over $|z|\ge r-2$ is at most $2\norm h_1\int_{|y|\ge(r-2)/2}h(y)\dd y$. For $u,v\ne0$, divide by $\norm{Tu}_2\norm{Tv}_2\ge\norm u_2\norm v_2/4$. Since $\int_{|y|\ge R}h(y)\dd y=O(R^{d-\gamma})$ for $R\ge1$, the absolute correlation is at most $C_3 r^{d-\gamma}$.

We recall why this bound passes to all square-integrable functions of the two Gaussian families, as in Gebelein's inequality \cite[Theorem~6]{NPY}. In two finite spans choose orthonormal bases in $L^2(\Omega)$ that diagonalize the cross-covariance matrix by singular value decomposition. Each family now consists of independent standard normal variables. The paired coordinates have correlations $\sigma_i\le\min\{1,C_3 r^{d-\gamma}\}$, and different pairs are independent. For a jointly Gaussian pair $(X,Y)$ with standard normal marginals and $\E[XY]=\sigma$, the identity
\[
 \E[e^{uX-u^2/2}e^{vY-v^2/2}]=e^{\sigma uv}
 \quad\text{for }u,v\in\R
\]
gives $\E[\mathrm{He}_j(X)\mathrm{He}_\ell(Y)]=\mathbf1_{\{j=\ell\}}\sigma^j$ for the normalized Hermite polynomials defined by $e^{ux-u^2/2}=\sum_{j\ge0}\mathrm{He}_j(x)u^j/\sqrt{j!}$. Products of these polynomials form an orthonormal basis of the $L^2$ space generated by each finite family of coordinates. Indeed a function orthogonal to all polynomials defines, on multiplication by Gaussian measure, a finite measure whose Laplace transform is entire with every derivative zero at the origin. Fourier uniqueness gives the assertion. In the cross expectation of two centered expansions, only equal degrees in paired coordinates and degree zero in unpaired coordinates contribute. Each surviving product contains at least one factor $\sigma_i$. Cauchy--Schwarz therefore gives the same correlation bound. Finite-coordinate functions are dense by the monotone class theorem. Applying the bound to centered indicators proves \eqref{eq:mix}, since $\cF_{a_t}(D)\subset\cF_G(D)$ and the bound for $r\le4$ follows by increasing $C_1$.
\end{proof}

By \eqref{eq:mix}, $a_t$ is ergodic. Indeed, let $U$ be a translation-invariant event of the coefficient field. For $\delta>0$ choose $U_R\in\cF_{a_t}(B_R)$ with $\Prob(U\triangle U_R)<\delta$, since the ball $\sigma$-fields generate $\cF_{a_t}(\rd)$. For a translate of $U_R$ by $y$ with $|y|>2R$, stationarity and invariance give $|\Prob(U)-\Prob(U)^2|\le4\delta+\alpha_{a_t}(|y|-2R)$. Let $|y|\to\infty$ and then $\delta\downarrow0$.

The scalar entry $(a_t)_{11}$ has covariance $t^2 B(x)/(1+t)^2$ at separation $x$. By \eqref{eq:decay} it is integrable and strictly positive at every sufficiently large separation. The even kernel $C_0$ in $R_G=C_0*C_0$ satisfies the integrability condition in \cite[(2.3)]{D} and the algebraic bound in \cite[(3.2)]{DLP}.

We use the Fourier transform $\widehat w(p)=\int_{\rd}e^{-\ii p\cdot x}w(x)\dd x$ on $L^1$ and its extension to $L^2$. Let $P$ be the orthogonal projection in $\cH$ onto the closed space of gradients of $\dot H^1$ functions. Its orthogonal complement consists of divergence-free fields, so its symbol is $P(p)=p\otimes p/|p|^2$ for $p\ne0$.

\begin{lemma}\label{lem:radial}
For $f=\grad\phi$, $g=\grad\psi$ and every tuple $\cA$ with $A_1$ symmetric positive definite, the solutions $v_n$ of \eqref{eq:rec} satisfy $\ip{g}{\grad v_n}=0$ for $1\le n\le2d$.
\end{lemma}
\begin{proof}
For $p\ne0$ put $Q(p)=p^\top A_1p$ and $Q_k(p)=p^\top A_k[p,\ldots,p]p$ for $2\le k\le2d$, with $k-1$ copies of $p$. Define
\[
 m_1(p)=-\frac{|p|^2}{Q(p)},\qquad
 m_n(p)=\frac{1}{Q(p)}\sum_{k=2}^n\ii^{k+1}Q_k(p)m_{n+1-k}(p)
 \quad\text{for }p\ne0,\quad 2\le n\le2d .
\]
By \eqref{eq:rec}, $\widehat{\grad v_n}(p)=\ii p\,m_n(p)\widehat\phi(p)$ almost everywhere. Since $Q_k$ has degree $k+1$, induction gives $m_n(r\omega)=r^{n-1}m_n(\omega)$ for $r>0$ and $\omega$ in the unit sphere $S^{d-1}$, with $m_n(-\omega)=(-1)^{n-1}m_n(\omega)$. All $m_n$ are smooth on the sphere since $Q>0$ there.

Let $\bar m_n$ be the surface average of $m_n$ on $S^{d-1}$. As $\widehat\phi$ and $\widehat\psi$ are radial and rapidly decreasing, Plancherel's theorem and polar coordinates give
\[
 \ip{g}{\grad v_n}=\frac{\bar m_n}{(2\pi)^d}
 \int_{\rd}|p|^{n+1}\overline{\widehat\psi(p)}\,\widehat\phi(p)\dd p
 \quad\text{for }1\le n\le2d .
\]
For even $n$, $m_n$ is odd and $\bar m_n=0$. For odd $n$, the integral including its prefactor equals $\bar m_n\int_{\rd}\psi(-\Delta)^{(n+1)/2}\phi$. This vanishes since the integer power of $-\Delta$ preserves support in $B_1$ and $\psi$ vanishes there.
\end{proof}

For $0<\eps\le1$ let $M_\eps$ denote multiplication by $b(\cdot/\eps)$. For $|z|<1$ define
\begin{equation}\label{eq:response}
 F_\eps(z)=\sum_{j=0}^\infty(-z)^j\E\ip{g}{(PM_\eps)^j f}.
\end{equation}
Since $\norm{PM_\eps}_{\mathrm{op}}\le1$ on $\cH$, the $j$th term has modulus at most $r^j\norm f_2\norm g_2$ on $|z|\le r<1$. Hence $F_\eps$ is holomorphic on $|z|<1$. The terms are measurable by joint measurability of $b$ and continuity of $P$ on the separable space $\cH$. Applying $P$ to the flux in \eqref{eq:pde} and using $Pf=f$ gives
\[
 (I+tPM_\eps)\grad u_{\eps,t}=-(1+t) f,\qquad
 F_\eps(t)=-\frac{\ip{g}{\E\grad u_{\eps,t}}}{1+t}
 \quad\text{for }0<t<1/2 .
\]
Here $I$ acts on $\cH$. The second identity follows by the norm-convergent Neumann series. In particular, Lemma~\ref{lem:radial} and Cauchy--Schwarz yield
\begin{equation}\label{eq:lower}
 \norm{g}_2\norm{\E\grad u_{\eps,t}-\grad U_{\eps,\cA}}_2
 \ge (1+t)|F_\eps(t)|
 \quad\text{for }0<t<1/2,\quad 0<\eps\le1 .
\end{equation}

Write $[z^j]F$ for the coefficient of $z^j$ in the Taylor expansion of a holomorphic function $F$ at zero. Let $\sigma_d$ be the surface area of $S^{d-1}$.
\begin{lemma}\label{lem:second}
The quadratic coefficient of \eqref{eq:response} satisfies
\begin{equation}\label{eq:positive}
 \lim_{\eps\downarrow0}\eps^{-\gamma}[z^2]F_\eps
 =\frac{3ce^{-V}(d-1)\gamma(\gamma+2)}{\sigma_d}
 \int_{\rd}\int_{\rd}
 \frac{\psi(x)\phi(y)}{|x-y|^{d+\gamma+2}}\dd y\dd x>0 .
\end{equation}
\end{lemma}
\begin{proof}
Since $Pg=g$ and $P=P^*$, \eqref{eq:response} gives
$[z^2]F_\eps=\E\ip{M_\eps g}{P M_\eps f}$.
Off the origin the kernel of $P$ is
\[
 K_{ij}(w)=\frac{1}{\sigma_d |w|^d}
 \left(\delta_{ij}-d\,\frac{w_iw_j}{|w|^2}\right)
 \quad\text{for }w\ne0,\quad 1\le i,j\le d ,
\]
where $\delta_{ij}$ is the Kronecker symbol. Indeed, the fundamental solution $\Gamma$ of $-\Delta$ has gradient $-w/(\sigma_d|w|^d)$ in every dimension $d\ge2$, as follows by integrating the normal flux on spheres. For $v\in C_c^\infty(\rd;\R^d)$ put $w_v=-\Gamma*\Div v$. Since $K=-\grad^2\Gamma$ off the origin, integration by parts gives $\grad w_v(x)=\int_{\rd} K(x-y)v(y)\dd y$ outside $\supp v$. Thus $\grad w_v$ is smooth and decays as $O(|x|^{-d})$ at infinity, so $\grad w_v\in\cH$. Its Fourier transform is parallel to $p$ for almost every $p\ne0$, and $\Div(\grad w_v-v)=0$. Hence $\grad w_v=Pv$.

For $x\in\supp(M_\eps g)$ and $y\in\supp(M_\eps f)$ we have $1\le|x-y|\le4$. Thus the pairing uses only the values of $K$ away from zero. As $|b|\le1$, Fubini's theorem and stationarity give
\begin{equation}\label{eq:pair}
 [z^2]F_\eps=\int_{\rd}\int_{\rd}
 \grad\psi(x)\cdot K(x-y)\grad\phi(y)\,
 B((x-y)/\eps)\dd y\dd x .
\end{equation}
By \eqref{eq:decay}, $\eps^{-\gamma}B(w/\eps)$ tends to $3ce^{-V}|w|^{-\gamma}$ uniformly for $1\le |w|\le4$. We may therefore take the limit in \eqref{eq:pair} before integrating by parts.

Put $D(w)=|w|^{-\gamma}K(w)$ for $w\ne0$. Since $\sum_i\partial_i K_{ij}=0$ away from zero and $K(w)w=(1-d)w/(\sigma_d |w|^d)$, differentiation gives
\[
 \sum_i\partial_i D_{ij}(w)=
 \frac{\gamma(d-1)w_j}{\sigma_d |w|^{d+\gamma+2}},
 \qquad
 -\sum_{i,j}\partial_j\partial_i D_{ij}(w)=
 \frac{(d-1)\gamma(\gamma+2)}{\sigma_d |w|^{d+\gamma+2}}
 \quad\text{for }w\ne0 .
\]
All indices run from $1$ to $d$. Integrating first in $x$ and then in $y$ transfers the two derivatives to $D(x-y)$. Since $\partial_{y_j}=-\partial_{w_j}$ on functions of $w=x-y$, the resulting kernel is $-\sum_{i,j}\partial_j\partial_i D_{ij}$. As $d\ge2$, the resulting kernel is positive on $\supp\psi\times\supp\phi$. Both functions are nonnegative with integral one, proving \eqref{eq:positive}.
\end{proof}

\section{The error at fixed contrast}

By \eqref{eq:positive}, the quadratic coefficient of $F_\eps$ is asymptotic to a positive multiple of $\eps^\gamma$. To deduce a statement at fixed $t$, we estimate this coefficient from the values of $F_\eps$ on subsets of the real axis. The argument allows the constant in \eqref{eq:target} to depend on $t$.

For $a>0$ write $\mathbb D_a=\{z\in\C:|z|<a\}$. Let $H=(H_n)_{n\ge1}$ be a sequence of holomorphic functions on $\mathbb D_1$, and for $s>0$ put
\[
 E_s(H)=\{t\in(0,1/2):\sup_{n\ge1}2^{sn}|H_n(t)|<\infty\}.
\]
\begin{lemma}\label{lem:prop}
Suppose that $\sup_{n\ge1,\,|z|\le1/2}|H_n(z)|<\infty$ and
$\liminf_{n\to\infty}2^{\gamma n}|[z^2]H_n|>0$. For every $s>\gamma$ and $m>0$,
\[
 |E_s(H)\cap(0,r)|=o(r^m)\quad\text{as }r\downarrow0 .
\]
\end{lemma}
\begin{proof}
Fix $s>\gamma$. Suppose that for some $m\ge1$ and $a>0$ there are arbitrarily small $r>0$ with
\begin{equation}\label{eq:size}
 |E_s(H)\cap(0,r)|\ge a r^m .
\end{equation}
It suffices to consider $m\ge1$ since the interval has length $r$. Fix $0\le q<s$. We show that any bound
\begin{equation}\label{eq:start}
 \sup_{|z|\le R}|H_n(z)|\le C_4 2^{-qn}
 \quad\text{for }n\ge1 ,
\end{equation}
on a fixed disk of radius $0<R\le1/2$ gives a bound of the same form on a smaller fixed disk with exponent $q'=q+(s-q)/(4m)$. The new radius and the constant may depend on $R,q,s,m,a$ and the sequence $H$, but are independent of $n$.

Choose $r$ satisfying \eqref{eq:size} so small that
\[
 r<R/2,\qquad \frac{2r}{R-r}\le\sqrt r,\qquad
 (32e/a)r^{1-m}\le r^{-m}.
\]
For $M\ge1$ let $E_{s,M}$ consist of $t\in(0,1/2)$ with $|H_n(t)|\le M2^{-sn}$ for all $n\ge1$. Each $E_{s,M}$ is relatively closed by continuity of every $H_n$, and $E_s(H)=\bigcup_{M\in\mathbb N}E_{s,M}$. By continuity of measure from below and \eqref{eq:size}, we may fix $M$ independently of $n$ such that $|E_{s,M}\cap(0,r)|\ge a r^m/2$.

For each sufficiently large $n$ set
\[
 N=\left\lfloor\frac{(s-q)n}{2m\log_2(1/r)}\right\rfloor\ge2,\qquad
 \delta=\frac{a r^m}{4N}.
\]
Choose $N$ points $x_1<\cdots<x_N$ of $E_{s,M}\cap(0,r)$ at mutual distances at least $\delta$. Indeed each choice removes an interval of length at most $2\delta$, and $2(N-1)\delta<a r^m/2$. Let $P_n$ be the polynomial of degree at most $N-1$ interpolating $H_n$ at these points. For $|z|\le r$ the numerator of each Lagrange basis polynomial is bounded by $(2r)^{N-1}$, and the denominator at $x_j$ has modulus at least $\delta^{N-1}(j-1)!(N-j)!$. Consequently
\begin{align*}
 \sup_{|z|\le r}|P_n(z)|
 &\le M2^{-sn}\frac{(4r/\delta)^{N-1}}{(N-1)!}\\
 &\le M2^{-sn}\big((32e/a)r^{1-m}\big)^{N-1}
 \le M2^{-(s+q)n/2}.
\end{align*}
The first inequality uses $\sum_{j=1}^N\binom{N-1}{j-1}=2^{N-1}$. The second follows from $(N-1)!\ge((N-1)/e)^{N-1}$ and $N/(N-1)\le2$. For the last bound use $(32e/a)r^{1-m}\le r^{-m}$ and $mN\log_2(1/r)\le(s-q)n/2$.

Put $\omega(z)=\prod_{j=1}^N(z-x_j)$. By the residue theorem, with positive orientation,
\[
 H_n(z)-P_n(z)=\frac{1}{2\pi\ii}\int_{|\zeta|=R}
 \frac{\omega(z)H_n(\zeta)}{\omega(\zeta)(\zeta-z)}\dd\zeta
 \quad\text{for }|z|\le r ,
\]
with the values at the nodes obtained by continuity. On $|\zeta|=R$ we have $|\omega(z)/\omega(\zeta)|\le(2r/(R-r))^N$ and $R/|\zeta-z|\le2$. By \eqref{eq:start} and $2r/(R-r)\le\sqrt r$,
\[
 \sup_{|z|\le r}|H_n(z)-P_n(z)|
 \le 2C_4\,2^{-qn}\left(\frac{2r}{R-r}\right)^N
 \le 2C_4 r^{-1/2}2^{-q'n}.
\]
The last inequality uses $N\ge(s-q)n/(2m\log_2(1/r))-1$, so $r^{N/2}\le r^{-1/2}2^{-(s-q)n/(4m)}$. As $q'\le(s+q)/2$, the bound for $P_n$ gives $\sup_{|z|\le r}|H_n(z)|\le (M+2C_4r^{-1/2})2^{-q'n}$ for all sufficiently large $n$. Increasing the constant covers the remaining indices.

Start with $q=0$ and $R=1/2$. After $j$ steps the exponent is $q_j=s(1-(1-1/(4m))^j)$. Choose a finite $j$ with $q_j>\gamma$. On the resulting disk of radius $R_j>0$, \eqref{eq:start} holds with exponent $q_j$ and a constant $C_5$ independent of $n$. Cauchy's estimate gives $2^{\gamma n}|[z^2]H_n|\le C_5 R_j^{-2}2^{-(q_j-\gamma)n}\to0$ as $n\to\infty$, contradicting the assumed positive lower limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Take $H_n=F_{2^{-n}}$ for $n\ge1$. By \eqref{eq:response},
$|H_n(z)|\le2\norm f_2\norm g_2$ for $|z|\le1/2$, and Lemma~\ref{lem:second} gives a strictly positive limit for $2^{\gamma n}[z^2]H_n$. Lemma~\ref{lem:prop} therefore gives the asserted measure estimate for $E_s=E_s(H)$. Fix $t\in(0,1/2)\setminus E_s$. By the definition of $E_s(H)$ we can choose $n_j\uparrow\infty$ with $2^{sn_j}|F_{2^{-n_j}}(t)|\ge j$. Put $\eps_j=2^{-n_j}$. By \eqref{eq:lower}, for every $\cA$ and every $j\ge1$ we have
\[
 \eps_j^{-s}\norm{\E\grad u_{\eps_j,t}-\grad U_{\eps_j,\cA}}_2
 \ge \frac{(1+t)j}{\norm g_2}.
\]
Since $\norm g_2>0$ and $\eps_j\downarrow0$, this proves \eqref{eq:lim}.
\end{proof}

\end{document}